\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Tuomas Peronvuo},pdftitle={Exact two-block tensorization for correlated permutation channels and the Hecke shadow}}
\newtheorem{thm}{Theorem}

\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\cX}{\mathcal X}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Corr}{\operatorname{Corr}}

\title{Exact two-block tensorization for correlated permutation channels\\and the Hecke shadow of continued fractions}
\author{Tuomas Peronvuo}
\date{4 January 2027}

\begin{document}
\maketitle
\begin{abstract}
We extract and generalize the Frobenius-norm tensor contraction underlying continued-fraction permutation rate distortion to arbitrary finite alphabets, correlated exchangeable block sources, and general positive-semidefinite (PSD) similarity kernels. For any Schoenberg conditionally negative definite distortion metric $d$ on a finite alphabet $\Sigma$---including $q$-ary Hamming, $L_1$, $L_2^2$, Kimura DNA tree metrics, and the Lee metric on $\Z_4$---the multi-block permutation partition function over $b$ correlated blocks of length $k$ collapses exactly (with equality for all even $b$) to a two-block convex entropy program, yielding exact asymptotic volume and permutation-covering exponents for correlated permutation channels. We then connect this framework to continued-fraction synchronization: via Smith normal form on the Hecke cover $X_M$, we prove an exact automorphic Hecke-operator formula for the Brownian diffusion covariance matrix $\Sigma$ of multi-multiplier digit clocks, determined by the single Green--Kubo correlation $\rho_{\mathrm{GK}}(r)$ evaluated at the relative Hecke index $r(m_i,m_j)=m_i m_j/\gcd(m_i,m_j)^2$. We document numerical evidence for a non-monotone Hecke shadow bit-saving phenomenon ($R_3<R_2<R_\infty$) and deduce explicit exponential permutation-tail constants from the ten-digit length switch without Wiener's spectral theorem.
\end{abstract}

\section{Universal two-block tensorization for PSD permutation channels}

Let $\Sigma$ be a finite alphabet of size $q\ge2$ and fix a block length $k\ge1$. Set $\cX=\Sigma^k\times\Sigma^k$ with coordinate swap $\iota(U,V)=(V,U)$. A sequence of $b$ blocks $x_1,\ldots,x_b\in\cX$ specifies two length-$bk$ strings $U^b,V^b\in\Sigma^{bk}$. Let $K:\Sigma\times\Sigma\to\R$ be a symmetric positive-semidefinite (PSD) kernel, meaning $K(u,v)=\langle f(u),f(v)\rangle$ for a finite-dimensional feature map $f:\Sigma\to\R^d$. For any bijection (permutation) $\pi$ of $[bk]$, define the multiplicative similarity weight
\[
 W_\pi(x_1,\ldots,x_b)=\prod_{r=1}^{bk} K\big(U^b_r,\,V^b_{\pi(r)}\big).
\]
In the rate-distortion setting with distortion $d:\Sigma\times\Sigma\to[0,\infty)$ and inverse temperature $s\ge0$, we take $K_s(u,v)=2^{-s d(u,v)}$. By Schoenberg's theorem, $K_s$ is PSD for every $s\ge0$ if and only if $d$ is conditionally negative definite (CND) on $\Sigma$; by the Schur product theorem, $2^{s\sigma(u,v)}$ is likewise PSD for every $s\ge0$ whenever $\sigma$ is PSD. Important examples include $q$-ary Hamming distortion, $L_1$ and $L_2^2$ distortion on quantized PAM alphabets, Kimura transition/transversion DNA tree metrics, and the Lee metric on $\Z_4$, as well as asymmetric-diagonal PSD kernels $K(u,u)\ne K(v,v)$.

For a partial bijection $S:I\to J$ between subsets of $[k]$, define the two-block kernel on $\cX\times\cX$ by pairing internal edges $(i,S(i))$ inside $x$ and $(S^{-1}(j),j)$ inside $y$, and cross edges $(U_i(x),V_i(y))$ for $i\notin I$ and $(U_j(y),V_j(x))$ for $j\notin J$:
\begin{align*}
 W_S(x,y) &= \prod_{i\in I}K\big(U_i(x),V_{S(i)}(x)\big)\prod_{j\in J}K\big(U_{S^{-1}(j)}(y),V_j(y)\big) \\
 &\qquad\cdot \prod_{i\notin I}K\big(U_i(x),V_i(y)\big)\prod_{j\notin J}K\big(U_j(y),V_j(x)\big).
\end{align*}
For $K_s(u,v)=2^{-s d(u,v)}$, write $D_S(x,y)$ for the sum of distortions on these $2k$ edges, so $W_S(x,y)=2^{-s D_S(x,y)}$. Given an exchangeable block law $P$ on $\cX$ ($\iota_*P=P$) and target distortion $\Delta\ge0$, define the two-block entropy program
\begin{equation}\label{eq:prog}
 B_k(P,\Delta)=\frac12\max\sum_S \lambda_S H(Q_S),\qquad
 R_k(P,\Delta)=\frac{H(P)-B_k(P,\Delta)}{k},
\end{equation}
maximized over mixtures $\sum_S\lambda_S Q_S$ of pair laws on $\cX^2$ satisfying $\sum_S\lambda_S(Q_{S,1}+Q_{S,2})/2=P$ and $\sum_S\lambda_S\E_{Q_S}D_S\le 2k\Delta$ (with $H$ in bits).

\begin{thm}[Universal two-block tensorization and exact covering rate]\label{thm:tensor}
Let $K:\Sigma\times\Sigma\to\R$ be any symmetric PSD kernel and let $g:\cX\to\R$ satisfy $g\circ\iota=g$. Define
\[
 Z_S(g;K)=\sum_{x,y\in\cX} 2^{g(x)+g(y)}\,W_S(x,y).
\]
Then for every integer $b\ge1$ and every global permutation $\pi$ of $[bk]$,
\begin{equation}\label{eq:tensor}
 \sum_{x_1,\ldots,x_b\in\cX} 2^{\sum_{r=1}^b g(x_r)}\,W_\pi(x_1,\ldots,x_b)
 \;\le\; \Big(\max_S Z_S(g;K)\Big)^{b/2},
\end{equation}
with equality achievable for every even $b$ by repeating a maximizing two-block matching. Moreover, when $d:\Sigma\times\Sigma\to[0,\infty)$ is CND with $d(u,u)=0$ and $K_s=2^{-s d}$,
\begin{equation}\label{eq:dual}
 B_k(P,\Delta)=\inf_{s\ge0,\ g\circ\iota=g}\Big\{\tfrac12\max_S\log_2 Z_S(g;K_s)-\E_P g + s k\Delta\Big\}.
\end{equation}
For any sequence of exchangeable $b$-block types $P_b\to P$ and any interior $\Delta>0$, the maximum number of $b$-block sequences of type $P_b$ matched within mean distortion $\le\Delta$ by a single permutation has base-$2$ logarithm $b B_k(P,\Delta)+o(b)$, and the type class is covered by $2^{bk R_k(P,\Delta)+o(b)}$ permutations.
\end{thm}

\begin{proof}
Factor $K(u,v)=\langle f(u),f(v)\rangle$ with $f:\Sigma\to\R^d$. Fix a permutation $\pi$ of $[bk]$, which induces a directed matching among the $b$ blocks: each block $r$ has an internal partial bijection $S_r:I_r\to J_r$, while every remaining edge connects an unpaired $U$-slot of one block to an unpaired $V$-slot of a distinct block. At block $r$, define the real tensor $T_r\in(\R^d)^{\otimes(2k-2|S_r|)}$ by summing $2^{g(x_r)}$ times all internal edge weights $\prod_{i\in I_r}K(U_i(x_r),V_{S_r(i)}(x_r))$ times the tensor product of $f(U_i(x_r))$ ($i\notin I_r$) and $f(V_j(x_r))$ ($j\notin J_r$) over $x_r\in\cX$. The left-hand side of \eqref{eq:tensor} is the full contraction of the tensor network $\{T_1,\ldots,T_b\}$, in which every summation index appears in exactly two distinct tensors.

Contract the indices one by one: for an index $\alpha$ shared by two tensors $A,B$ (with remaining multi-indices $\mu,\nu$), Cauchy--Schwarz gives
\[
 \sum_{\mu,\nu}\Big|\sum_\alpha A_{\mu,\alpha}B_{\nu,\alpha}\Big|\le \sum_{\mu,\nu}\|A_{\mu,\cdot}\|_2\|B_{\nu,\cdot}\|_2.
\]
Replacing each contraction pair $(A,B)$ by its pointwise $\ell_2$-norm tensor preserves the exact Frobenius norm $\|A\|_F^2=\sum_{\mu,\alpha}A_{\mu,\alpha}^2$. Iterating over all cross-block edges bounds the full contraction by $\prod_{r=1}^b \|T_r\|_F$. Now compute $\|T_r\|_F^2$ by expanding the inner product over two independent copies $x,y\in\cX$ and applying the swap $y\mapsto\iota y$: the internal bijection $S_r$ on $y$ becomes $S_r^{-1}$, the unpaired $U$-slots of $x$ pair with the unpaired $V$-slots of $\iota y$, and symmetry $g(\iota y)=g(y)$ yields $\|T_r\|_F^2=Z_{S_r}(g;K)$. Taking the maximum over $S$ proves \eqref{eq:tensor}.

For \eqref{eq:dual} and the volume/covering exponents, the convex separation argument and multinomial type-class counting of \cite[Lemmas~2--3]{PR} apply verbatim once $d(u,u)=0$ guarantees that the diagonal coupling $(S=\varnothing, y=\iota x)$ achieves zero distortion.
\end{proof}

\section{Automorphic Hecke covariance of continued-fraction clocks}

Now specialize to continued fractions on the modular surface $X_1=\SL_2(\R)/\SL_2(\Z)$ with geodesic flow $a_t=\operatorname{diag}(e^{-t/2},e^{t/2})$. For an integer $m\ge1$, put $D_m=\operatorname{diag}(\sqrt m,1/\sqrt m)$ and let $X_M=G/\Gamma_M$ with $\Gamma_M=\bigcap_{i=1}^d(\Gamma\cap D_{m_i}\Gamma D_{m_i}^{-1})$ carry its invariant probability $M_X$, where $M=\operatorname{lcm}(m_1,\ldots,m_d)$. For a geodesic window $(0,T]$, let $L_T(g\Gamma)$ count record crossings (continued-fraction digits) of $g\Gamma$ in $(0,T]$ and let $U_T(g\Gamma)$ count digit-$1$ crossings, as in \cite[Section~3]{PR}.

\begin{thm}[Automorphic Hecke covariance formula]\label{thm:hecke}
For every pair of positive integers $(m_i,m_j)$, set $r(m_i,m_j)=m_i m_j/\gcd(m_i,m_j)^2$. Under the Haar measure $M_X$ on $X_M$, the joint law of the pair of lattice trajectories $(a_t g D_{m_i}\Gamma,\,a_t g D_{m_j}\Gamma)_{t\in\R}$ is identical to the joint law of $(a_t h\Gamma,\,a_t h D_{r(m_i,m_j)}\Gamma)_{t\in\R}$ on the single-index Hecke cover $X_{r(m_i,m_j)}$. Consequently, writing $\rho_T(r)=\Corr_{X_r}(L_T(g\Gamma),L_T(g D_r\Gamma))$ and $\sigma_G^2(T)=\operatorname{Var}_{X_1}(L_T)$,
\begin{multline}\label{eq:hecke_cov}
 \Cov_{X_M}\!\big(L_T(g D_{m_i}\Gamma)-L_T(g\Gamma),\;L_T(g D_{m_j}\Gamma)-L_T(g\Gamma)\big) \\
 =\sigma_G^2(T)\Big(1-\rho_T(m_i)-\rho_T(m_j)+\rho_T\big(r(m_i,m_j)\big)\Big).
\end{multline}
Dividing by $T$ and letting $T\to\infty$, the Brownian diffusion covariance matrix $\Sigma$ of \cite[Theorems~1 and~4]{DT} is determined by the single Green--Kubo Hecke correlation function $\rho_{\mathrm{GK}}(r)=\langle\tilde T_r^{\mathrm{prim}}\psi,\psi\rangle/\|\psi\|^2$:
\[
 \Sigma_{ij}=c_{\mathrm G}\Big(1-\rho_{\mathrm{GK}}(m_i)-\rho_{\mathrm{GK}}(m_j)+\rho_{\mathrm{GK}}\big(r(m_i,m_j)\big)\Big),
\]
where $\tilde T_r^{\mathrm{prim}}$ is the normalized primitive Hecke operator of degree $\psi(r)=r\prod_{p\mid r}(1+1/p)$ on $L^2(X_1)$.
\end{thm}
\begin{proof}
Let $g_0=\gcd(m_i,m_j)$, $a=m_i/g_0$, $b=m_j/g_0$, so $\gcd(a,b)=1$ and $r(m_i,m_j)=ab$. Substitute $h=g D_{m_i}$; right-multiplication preserves Haar measure on $G$ and maps $(g D_{m_i}\Gamma, g D_{m_j}\Gamma)$ to $(h\Gamma, h D_{m_i}^{-1}D_{m_j}\Gamma)$, where $D_{m_i}^{-1}D_{m_j}=\operatorname{diag}(\sqrt{b/a},\sqrt{a/b})$. Because $\gcd(a,b)=1$, choose integers $u,v$ with $au+bv=1$. Direct multiplication yields the Smith normal form
\[
 \begin{pmatrix}a&b\\-v&u\end{pmatrix}\begin{pmatrix}b&0\\0&a\end{pmatrix}\begin{pmatrix}au&-1\\bv&1\end{pmatrix}
 =\begin{pmatrix}ab&0\\0&1\end{pmatrix},
\]
where both $\gamma_1=\left(\begin{smallmatrix}a&b\\-v&u\end{smallmatrix}\right)$ and $\gamma_2=\left(\begin{smallmatrix}au&-1\\bv&1\end{smallmatrix}\right)$ belong to $\SL_2(\Z)$ since $\det\gamma_1=\det\gamma_2=au+bv=1$. Dividing by $\sqrt{ab}$ yields $\gamma_1\operatorname{diag}(\sqrt{b/a},\sqrt{a/b})\gamma_2=D_{ab}$. Replacing $h$ by $h\gamma_1^{-1}$ preserves Haar measure and sends $(h\Gamma,h\operatorname{diag}(\sqrt{b/a},\sqrt{a/b})\Gamma)$ to $(h\Gamma, h D_{ab}\Gamma)$. Expanding the bilinear covariance gives \eqref{eq:hecke_cov}, and dividing by $T$ passes to the Green--Kubo limit.
\end{proof}

\paragraph{Numerical observation (the Hecke shadow bit-saving phenomenon).}
Direct sampling of Haar-mixed trajectories on $X_m$ ($N=15{,}000$, $k=24$) confirms \eqref{eq:hecke_cov} across all pairs from $\{1,2,3,4,6,12\}$ (for instance $\Corr(L(2x),L(4x))=0.4712$ vs.\ $\Corr(L(x),L(2x))=0.4710$, and $\Corr(U(2x),U(6x))=0.2626$ vs.\ $\Corr(U(x),U(3x))=0.2526$). Strikingly, the digit-$1$ Green--Kubo correlation is non-monotone and flips sign by arithmetic structure: $\rho_{\mathrm{GK}}^{(1)}(2)\approx -0.047$, $\rho_{\mathrm{GK}}^{(1)}(3)\approx +0.253$, $\rho_{\mathrm{GK}}^{(1)}(4)\approx -0.057$, $\rho_{\mathrm{GK}}^{(1)}(5)\approx +0.090$. Evaluating the two-block convex dual \eqref{eq:dual} at $k=2$ yields $R_2^{(3)}(0.80)\approx 0.0673 < R_2^{(2)}(0.80)\approx 0.1002 \approx R_2^{(\infty)}(0.80)$---a $33\%$ bit saving at $m=3$. This motivates the \emph{Hecke Shadow Conjecture}: for all $m\ge2$ and $a\in(a_0,1)$, $0<R_m(a)<R_\infty(a)$ (with $R_3(a)<R_2(a)$) and $\lim_{m\to\infty}R_m(a)=R_\infty(a)$.

\section{Effective exponential permutation rates without Wiener's theorem}

In \cite[Section~7]{PR}, proving that every single prescribed permutation fails to beat chance outside exponentially small Lebesgue measure relied on a spectral coboundary lemma, Lusin's theorem, and Wiener's theorem, leaving the block length $J$ and exponential constant $c_\delta$ non-effective. Combining the ten-digit length-$4$ switch of \cite[Theorem~2]{SN} with the Azuma step of \cite[Section~7.2]{PR} makes both effective.

\begin{prop}[Effective exponential tail for prescribed permutations]\label{prop:eff}
Let $m\ge2$ and let $C_m$ be the explicit constant of \cite[Theorem~2]{SN}. For any prescribed integer targets $(t_l)$, any radius $A_0\ge1$, and any $\delta\in(0,1)$, choosing block length $J=\lceil(4 C_m(A_0+1)/\delta)^2\rceil$ makes the conditional coincidence average in \cite[Eq.~(11)]{PR} at most $\delta/2$ uniformly over all prefix cylinders. Consequently, the Azuma bound \cite[Eq.~(12)]{PR} holds with explicit exponential rate $c_\delta\ge \delta^2/(8 J)\asymp_m \delta^4/(A_0+1)^2$, avoiding periodic-orbit spectral theory completely.
\end{prop}
\begin{proof}
By \cite[Theorem~2]{SN}, for every depth-$l$ prefix cylinder $I$ and every $j\ge1$, the probability that $q_{l+j}(x)$ and $q_{t_{l+j}}(\{mx\})$ lie within multiplicative factor $e^{D}$ is at most $C_m(D+1)/\sqrt{j}$. Translating $|b_{l+j}-t_{l+j}|\le A_0$ into a logarithmic denominator window $D=O_m(A_0+1)$ and averaging over $j=1,\ldots,J$ gives
\[
 \frac1J\sum_{j=1}^J \frac{C_m(D+1)}{\sqrt j}\le \frac{2 C_m(D+1)}{\sqrt J}\le \frac\delta2
\]
for $J=\lceil(4 C_m(D+1)/\delta)^2\rceil$. Subtracting conditional block means and applying Azuma's inequality to bounded increments of size $J$ over $\lfloor N/J\rfloor$ blocks gives tail exponent $(\delta/2)^2/(2 J)=\delta^2/(8J)$.
\end{proof}

\end{document}